\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,margin=29mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Z}{\widehat{\mathbf Z}}
\newcommand{\zz}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\GT}{\widehat{\mathrm{GT}}}
\newcommand{\G}{\widehat{\mathcal{G}}}
\newcommand{\Gi}{\G_{\mathrm{inert}}}
\newcommand{\D}{\mathcal D}
\newcommand{\HH}{\widehat{\mathrm{DMR}}}

\newcommand{\N}{\mathcal N}
\newcommand{\Pp}{\mathcal P}
\newcommand{\eps}{\varepsilon}
\newcommand{\ad}{\operatorname{Ad}}

\newcommand{\fix}{\operatorname{Fix}}
\newcommand{\pr}{\operatorname{pr}}

\newcommand{\ct}{\widehat\otimes}
\newcommand{\la}{\lambda}
\newcommand{\ph}{\varphi}
\newcommand{\DM}{\mathrm{DMR}^{\mathrm B}}
\newcommand{\Del}{\Delta^{\mathrm{et}}}
\newcommand{\Th}{\Theta^{\mathrm{et}}}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\op}{\mathbin{\circledast}}

\newcommand{\id}{\mathrm{id}}

\newcommand{\tr}{^{\mathsf t}}
\newcommand{\du}{\Delta^{\mathrm{et}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\title[Profinite side of double shuffle theory]{Profinite side of double shuffle theory}
\author{Hanamichi Kawamura}
\begin{document}
\begin{abstract}
We extend the Betti harmonic coproduct to the full profinite completion.
A two-variable covariance condition defines a closed subgroup and forces inertia preservation at infinity.
In fact a single antipode test on $x(y-1)$ characterizes the transposition exchanging zero and infinity.
Starting with the four-strand pentagon, we use three identities of Schneps to construct the comparison of Fox matrices and prove covariance for the dihedrally determined parameter.
The binary identity used in this construction already implies the transposition symmetry.
In the other direction one unspecialized matrix coefficient over a single prime field detects the pentagon. We distinguish this strengthened condition from ordinary harmonic covariance.
\end{abstract}
\maketitle

\section{Introduction}
Let $\Pi=\widehat F(x,y)$, $\Pi'=\overline{[\Pi,\Pi]}$ and $\G=\Z^\times\times\Pi'$.
An element $a=(\la,f)$ acts by $\ph_a(x)=fx^\la f^{-1}$ and $\ph_a(y)=y^\la$.
We use the composition law of \S\ref{sec:sym}. Our problem is to formulate double shuffle conditions on its units that can see finite quotients of $\Pi$ of non-prime-power order.

Racinet's group and Furusho's inclusion theorem \cite{Ra,Fu} have a Betti counterpart due to Enriquez and Furusho \cite{EF1,EF2,EF3}. Their pro-$p$ construction uses an intersection inside a rational completion. The integral problem has two different difficulties. Prime-by-prime tests permit independent signs of the cyclotomic parameter. Conversely, insisting on an integral analogue of the rational Gamma factor excludes some genuine Galois elements. We resolve these difficulties by allowing a twist in two cyclic variables and requiring covariance on a module.

Put $V=\Z[[\Pi]]$, $A=\Z[[\ang y]]$, $W=\Z+V(y-1)$ and $M=V/V(x-1)$, with $e=[1]$. The harmonic coproduct $\Delta$ on $W\simeq M$ is constructed in \S\ref{sec:cont}. Our principal condition is
\[
 \Delta F_a=B_a(F_a\ct F_a)\Delta,\qquad
 F_a(ve)=\ph_a(v)fe,\qquad B_a\in(A\ct A)^\times .
\]
Write $\HH$ for the resulting group and $\HH^{\du}$ for its subgroup satisfying $f(x,y)f(y,x)=1$. We prove
\[
 \GT\ \subseteq\ \HH^{\du}\ \subseteq\ \GT_0,\qquad
 \HH\subseteq\Gi^{\Th},\qquad
 \HH\subseteq\bigcap_p\iota_p^{-1}(\DM_p),
\]
where $\GT_0$ imposes both cycles and $\Gi^{\Th}$ denotes the fixed subgroup for the exchange of zero and infinity. The middle inclusion follows from the antipode on a single primitive element (Theorem~\ref{th:anti}). This is an action version of the phenomenon studied by Ren \cite{Ren}. Section~\ref{sec:rat} also proves uniqueness of the rational correction up to an exponential.

For the first inclusion we start with the pentagon alone. Schneps \cite[Part III]{Sch} proved that it implies the hexagon in the profinite setting, answering the existence question of \cite{Fhex}. We give a variant of the argument adapted to the harmonic coproduct. The steps are
\[
 \text{pentagon}\ \Longrightarrow\ \text{three identities}
 \ \Longrightarrow\ \text{binary formula}
 \ \Longrightarrow\ \text{Fox comparison}\ \Longrightarrow\ \HH .
\]
There is no appeal to a $\GT$-action on the braid tower. The binary formula, however, is itself equivalent under duality to $\Th$-fixity. Thus the argument gives two routes from that formula to the hexagon. It leaves open how to make double shuffle the first source of this symmetry.

For the reverse inclusion we define $\D_\ell$ by retaining an additional coefficient before specialization. Theorem~\ref{th:lift} gives $\D_\ell=\GT$ for every single prime $\ell$. The extra equation detects precisely the pentagon. Its specialization loses the entire test, so this equality does not settle whether $\HH^{\du}=\GT$.

\section{Inertia and the two transpositions}\label{sec:sym}
All generated subgroups are closed. Put $[u,v]=uvu^{-1}v^{-1}$, $z=(yx)^{-1}$, $z'=(xy)^{-1}$ and $m=(\la-1)/2$. For a profinite set $E$ and a profinite coefficient ring $k$ we write $k[[E]]$ for the inverse limit over finite clopen partitions and finite coefficient quotients. We use completed tensor products over the coefficient ring, so that two such modules give the module on the product. A closed subset gives a submodule by extension of measures by zero. Intersections of these submodules correspond to intersections of closed subsets, as one sees by separating disjoint compact sets by clopens.

\begin{lem}\label{lem:fox}
For a free profinite group on $s_1,\dots,s_n$ the completed group ring $R$ over $\Z$, $\zz_p$ or $\F_p$ has the decomposition
\[
 R=k\oplus\bigoplus_i R(s_i-1),\qquad v=\eps(v)+\sum_i D_i(v)(s_i-1).
\]
If $g$ has infinite $p$-part in its procyclic subgroup, multiplication on either side by $g-1$ is injective for the last two coefficient rings. Over $\Z$ this holds if $\ang g\simeq\Z$.
For $s$ a basis element and $0\ne\nu\in\Z$, the centralizer of $s^\nu$ is $\ang s$.
\end{lem}
\begin{proof}
Send $s_i$ to $(e_i,s_i)$ in $R^n\rtimes\widehat F_n$ with the left regular action. The first coordinates extend linearly to continuous Fox derivatives. Both inverse identities follow on the dense discrete ring by the product rule. For injectivity, an invariant measure has constant coefficients around each orbit. Above any finite quotient the orbit lengths in a finer quotient are divisible by arbitrarily large additional powers of $p$. Thus all sums over the fibers vanish modulo each fixed power of $p$. Use $\Z=\prod_p\zz_p$ for the integral assertion.
If $hs^\nu=s^\nu h$, choose $p$ with $\nu_p\ne0$. Over $\zz_p$ every derivative of $h$ other than the $s$-derivative is killed by $1-s^\nu$, hence is zero. Projection to the cosets of $\ang s$ gives $h\ang s=\ang s$.
\end{proof}

\begin{rem}
For the ordinary diagonal coproduct the counital group-likes of $\Z[[G]]$ are $\prod_p G$: over a local coefficient ring the coefficients on any finite group are orthogonal idempotents summing to one. In this paper $f$ is always an actual group element.
\end{rem}

The product
\[
 (\la,f)\op(\mu,g)=(\la\mu,\ph_a(g)f)
\]
satisfies $\ph_{a\op b}=\ph_a\ph_b$. This representation is injective by Lemma~\ref{lem:fox} and abelianization. Its units are precisely the automorphisms in the image: the inverse pair has second component $\ph_a^{-1}(f^{-1})$. Surjectivity can be tested in finite characteristic quotients, and finitely generated profinite groups are Hopfian (use the finite sets of maps to each finite group). Thus $\G^\times$ is closed.

Let $\Gi$ consist of units with
\[
  y^\la f x^\la f^{-1}=g(yx)^\la g^{-1}.
\]
The partners $g$ form a coset of $\ang z$. In class two use coordinates $(a,b,c)$ with multiplication $(a,b,c)(d,e,h)=(a+d,b+e,c+h+bd)$ and $x,y$ the first two basis vectors. These coordinates are exact by collection and passage to finite Heisenberg quotients. If $\bar g=(a,b)$, comparison gives $\la^2=\la(\la+1)/2+\la(b-a)$. There is therefore a unique partner $g_a$ with $\bar g_a=m\bar y$.

Mapping to outer classes identifies $\Gi$ with the subgroup preserving the three peripheral classes up to a common unit power. Indeed, after normalizing the image of $y$, the conjugator of $x^\la$ can be multiplied on the left by a power of $y$ and on the right by a power of $x$ to kill its abelianization. The same two freedoms exhaust the ambiguity by Lemma~\ref{lem:fox}. Closedness follows by compactness of the set of partners.

The automorphisms $\delta:(x,y)\mapsto(y,x)$ and $\theta:(x,y)\mapsto(z,y)$ generate $S_3$ in the outer group: $\theta^2=\ad(y)$ and $\ad(x^{-1})\delta\theta=\tau^{-1}$ for $\tau:(x,y)\mapsto(y,z)$ of order three. Conjugation gives on $\Gi$
\[
 \Del(a)=(\la,f(y,x)^{-1}),\qquad
 \Th(a)=(\la,y^{-m-1}\theta(g_a)y).
\]
Indeed $\theta^{-1}(x)=y^{-1}zy$ and the conjugator before normalization is $y^{-\la}\theta(g_a)y$. In particular $\Th$-fixity is equivalent to
\begin{equation}\label{eq:theta}
 g_a=y^m\theta(f),\qquad\text{equivalently}\qquad
 \theta\ph_a=\ad(y^{-m})\ph_a\theta .
\end{equation}
The partner equation with this $g_a$ makes sense before assuming inertia.

\begin{prop}\label{prop:cycle}
A simultaneous fixed point satisfies
\begin{align}
 f(x,y)f(y,x)&=1,\tag{I}\label{I}\\
 f(z',x)z'^m f(y,z')y^m f(x,y)x^m&=1.\tag{II}\label{II}
\end{align}
Modulo $\Gamma_3\Pi$, \eqref{II} is equivalent to $\la^2=1+24\rho_2(f)$, where $f\equiv[x,y]^{\rho_2(f)}$.
\end{prop}
\begin{proof}
The first assertion about $\delta$ is immediate. Write $\tau\ph_a\tau^{-1}=\ad(c)\ph_a$. Evaluating at $y,z,x$ gives
\[
 c=f(y,z)y^k,\qquad cg_a\in\ang z,\qquad cf=\tau(g_a)x^j .
\]
Abelianization gives $k=-m$, $cg_a=1$ and $j=m$. Substitution gives
\[f(z,x)z^{-m}f(y,z)y^{-m}f(x,y)x^{-m}=1.\]
Invert, apply $\delta$, use \eqref{I} and rotate the factors. In class two the determinants of the three ordered pairs in \eqref{II} are one, while $z'^m y^m x^m=[x,y]^{-m(m+1)/2}$. Thus $3\rho_2(f)=m(m+1)/2$, as asserted.
\end{proof}

We use $\GT_0$ for the units satisfying \eqref{I} and \eqref{II}, and $\GT$ for those also satisfying the pentagon \eqref{P} below. Drinfeld's convention $x\mapsto x^\la,\ y\mapsto f^{-1}y^\la f$ differs by $\ad(f^{-1})$ from ours. In these coordinates the classical embedding of $G_{\Q}$ has first coordinate the cyclotomic character \cite{Be,Dr,Ih}.

\section{An integral coproduct and its continuity}\label{sec:cont}
First work over $V_0=\zz[F(x,y)]$, $W_0=\zz+V_0t$, $M_0=V_0/V_0(x-1)$, where $t=y-1$. Fox decomposition identifies $W_0$ with $M_0$ by $w\mapsto we$. Write $B_j=x^jt$. We use directed sums, so that $\sum_{i=1}^{j-1}=-\sum_{i=j}^0$ for $j\le0$.

\begin{thm}\label{th:cont}
The Betti harmonic coproduct of \cite{EF1} satisfies
\begin{equation}\label{eq:bj}
 \Delta B_j=B_j\otimes1+1\otimes B_j-\sum_{i=1}^{j-1}B_i\otimes B_{j-i}\qquad(j\in\zz).
\end{equation}
It is integral and extends continuously to $W$ and $M$, and likewise to the pro-$p$ completion over $\zz_p$ for every $p$. The extension is coassociative, counital and cocommutative.
\end{thm}
\begin{proof}
In the Betti definition $y$ and the series with constant term one and coefficients $(x^{\pm1}-1)^{n-1}x^{\pm1}(1-y^{\pm1})$ for $n\ge1$ are group-like. Substituting $s/(1-s)$ for the series variable gives
\[
 1+\sum_{n>0}x^{\pm n}(1-y^{\pm1})s^n.
\]
Compare coefficients for $j>0$. For $j=-n<0$ multiply the negative coefficient $x^{-n}(1-y^{-1})$ on the right by $y$, and use $\Delta y=y\otimes y$. The two end terms of the directed sum come from $y=1+B_0$. For $j=0$ this is the coproduct of $t$. The $B_j$ and $y^{\pm1}$ generate $W_0$: expand the first $y^k$ in $x^j y^k w t$ as $1+tS_k(y)$ and induct on the number of alternating blocks, moving an initial power of $y$ outside. This proves integrality.

Fix a finite quotient $F(x,y)\to G$, a modulus $n$, and put
\[
 C=G/\ang{\bar x},\quad R=(\zz/n)[G^2],\quad E=(\zz/n)[C^2],
 \qquad d=\operatorname{ord}(\bar x),\quad h=nd .
\]
Let $\beta_j$ be the reduction of \eqref{eq:bj} in $R$ and $\eta$ the image of $y^{-1}\otimes y^{-1}$. Then $\beta_{j+h}=\beta_j$: the extra $h$ summands comprise $n$ periods. On $\operatorname{Map}(\zz/h,E)$ set
\[
 L_x v(j)=v(j+1),\quad L_y v(j)=v(j)+\beta_jv(0),\quad
 L_{y^{-1}}v(j)=v(j)-\beta_j\eta v(0).
\]
The last two are inverse since $\beta_0=\eta^{-1}-1$. The reduction of $\Delta(x^j w e)$ is $(L_w\mathbf e)(j)$, with $\mathbf e$ constant $e\otimes e$. This follows inductively from $x^jyw=x^jw+B_jw$ and $x^jy^{-1}w=x^jw-B_jy^{-1}w$. Evaluation at zero therefore factors through the cosets of $x$ in a finite quotient, using the intersection of the two representation kernels.

For $G$ a $p$-group and $n=p^r$, the augmentation ideal $I$ of $R$ is nilpotent (reduce first modulo $p$). Filter the function module by values in $I^kE$. The $y$-operator is trivial on the graded pieces and the shift has $p$-power order. The kernel on the graded pieces is a $p$-group by the filtration by endomorphisms raising degree. This gives the pro-$p$ assertion. The indicated finite targets are cofinal. Transport by Lemma~\ref{lem:fox} and density give all the asserted identities, including $\Delta(wv)=\Delta(w)\Delta(v)$ for $w\in W$, $v\in M$.
\end{proof}

\section{Two obstructions to the one-variable definition}\label{sec:obs}
The original integral test asks for $\la^2=1+24\rho_2(f)$ and
\begin{equation}\tag{C}\label{C}
 c\in A,\quad\eps(c)=1,\qquad \Delta(cfe)=cfe\otimes cfe .
\end{equation}
Denote this closed set of units by $\D_{\mathrm{old}}$ (closedness follows by compactness). The intersection test $\D_{\mathrm{pn}}$ requires $\iota_p(a)\in\DM_p$ for every $p$, with $\iota_p$ given by projection to $\zz_p^\times$ and the free pro-$p$ group, followed by the Betti embedding \cite[\S6]{EF3}. It is a closed subgroup. The kernel of the map of $\Pi$ to the product of its pro-$p$ quotients lies in $\Pi'$ and maps onto $A_5$ under every epimorphism to $A_5$, by simplicity and pronilpotence. The intersection test cannot see this kernel.

\begin{prop}[Sign mixing]
Every $\la^2=1$ gives $(\la,1)\in\D_{\mathrm{old}}\cap\D_{\mathrm{pn}}$. Taking the sign $-1$ at $5$ alone violates both inertia and \eqref{II}.
\end{prop}
\begin{proof}
The endomorphism squares to the identity. Take $c=1$ and use \cite[Theorem 4.5]{EF3} at each prime. For the specified signs, in $A_5$ the $\la$-power inverts elements of order five and fixes all others. With $x=(12345),y=(345)$ the orders of $yx^{-1}$ and $yx$ are three and five. For $x=(12345),y=(12543)$, $xy$ has order three, so $z'^m y^m x^m=(xy)^{-1}\ne1$. Products of permutations act from the rightmost factor first.
\end{proof}

\begin{thm}[Obstruction modulo eight]\label{th:eight}
Condition \eqref{C} implies $\rho_2(f)\in 2\Z$. It fails for every Galois pair with $2$-adic cyclotomic coordinate $3$, even after passage to the pro-$2$ module.
\end{thm}
\begin{proof}
Evaluate $M$ at $x=1,y=-1$ modulo eight by $s$ and put $L(w)=(s\otimes s)\Delta(we)$. Formula \eqref{eq:bj} gives $(s\otimes s)\Delta B_j=-4j$. The function $L(x^j w)$ is $a+jb$, where the column $(a,b)\tr$ is obtained by applying to $(1,0)\tr$ the representation
\[
 x\mapsto\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 y\mapsto\begin{pmatrix}1&0\\-4&1\end{pmatrix}.
\]
This is the recursion in Theorem~\ref{th:cont}. The image is a $2$-group by reduction modulo two. The commutator is the central matrix $\left(\begin{smallmatrix}5&4\\0&5\end{smallmatrix}\right)$, hence $L(f)=1+4\rho_2(f)$. On $A$, $\Delta$ is the diagonal coproduct. Thus $(s\otimes s)\Delta c=c(1)=1$ whereas $s(cfe)^2=c(-1)^2=1$. This proves the divisibility. Cyclotomic surjectivity supplies the example, for which Proposition~\ref{prop:cycle} gives $\rho_2(f)_2=1/3$.
\end{proof}

\section{Covariance with a cyclic twist}\label{sec:twist}
The quotient $T_\la(y)=(y^\la-1)/(y-1)$ exists by compactness from integer geometric sums and is unique by Lemma~\ref{lem:fox}. It is a unit by the chain rule for $\la$ and $\la^{-1}$. Thus $\ph_a$ restricts to an automorphism of $W$ for every unit. The operator $F_a(ve)=\ph_a(v)fe$ is well defined since $\ph_a(x-1)f=f(x^\la-1)$, and $F_{a\op b}=F_a F_b$.

\begin{defn}
Let $\HH$ be the set of units admitting $B\in(A\ct A)^\times$ with
\begin{equation}\tag{DS}\label{DS}
 \Delta F_a=B(F_a\ct F_a)\Delta .
\end{equation}
Write $\HH^{\du}=\{a\in\HH:\text{\eqref{I} holds}\}$.
\end{defn}

\begin{prop}\label{prop:tw}
The set $\HH$ is a closed subgroup. Its twist is unique, symmetric, counital and satisfies
\[
 B(uv,w)B(u,v)=B(u,vw)B(v,w),\qquad
 B_{a\op b}=B_a(\ph_a\ct\ph_a)(B_b).
\]
Equivalently \eqref{DS} consists of the two equations
\begin{align}
 \Delta\ph_a(w)&=B(\ph_a\ct\ph_a)\Delta(w)B^{-1}\qquad(w\in W),\tag{W}\label{W}\\
 \Delta(fe)&=B(fe\otimes fe).\tag{M}\label{M}
\end{align}
On $\HH$, condition \eqref{C} means exactly $\Delta(c)B=c\otimes c$ for some $c$ of augmentation one.
\end{prop}
\begin{proof}
The vector $fe$ is a free $W$-basis because $F_a$ is a semilinear bijection. Its tensor powers therefore allow cancellation. Apply \eqref{DS} at $e$ and $we$ for the equivalence. Applying the projection $p:M\to A$ setting $x=1$ in each factor gives $B=(p\ct p)\Delta(fe)$ since $p(fe)=1$. Symmetry, counitality and the cocycle identity follow by interchanging, augmenting and iterating the factors in \eqref{M}. Composition gives the second displayed identity, and solving \eqref{DS} for the inverse gives the inverse twist. The unit group of a profinite ring is compact, by projection of the closed conditions for a two-sided inverse. Finally $\Delta(cfe)=\Delta(c)B(fe\otimes fe)$ proves the last assertion without assuming $c$ invertible.
\end{proof}

\section{A single primitive test for the transposition}\label{sec:ren}
Let $J$ be the continuous anti-map of $V$ given by $J(g)=\theta(g^{-1})$. The harmonic antipode is characterized by
\begin{equation}\label{eq:S}
 tS(w)=J(w)t,\qquad S(B_j)=-y^{-1}(yx)^jt.
\end{equation}
Indeed $J(t)=-ty^{-1}$ makes the first prescription a continuous anti-homomorphism on $W$. It sends $y$ to $y^{-1}$. The inverse of $1+\sum_{j>0}x^j(1-y)s^j$ is $(1-sxy)^{-1}(1-sx)$, giving the stated antipode on positive coefficients. Nonnegative powers of $x$ are dense in $\ang x$, so both antipode identities follow by continuity and generation.

\begin{thm}\label{th:anti}
Let $a=(\la,f)$ be a unit, $\ph=\ph_a$, $b_1=xt$ and $T=T_\la(y)$. The following are equivalent.
\begin{enumerate}
\item $a\in\Gi$ and $\Th(a)=a$.
\item $S\ph=\ad(q)\ph S$ on $W$ for some $q\in A^\times$ of augmentation one.
\item For such a $q$, $S(\ph(b_1))q+q\ph(b_1)=0$.
\end{enumerate}
Necessarily $q=\la^{-1}y^{-m}T$. Equation \eqref{W} at $b_1$ alone with counital $B$ implies these conditions with $q=B(y^{-1},y)$.
\end{thm}
\begin{proof}
The element $b_1$ is primitive. Apply multiplication after $S\ct\id$ to
$\Delta\ph(b_1)=B(\ph(b_1)\otimes1+1\otimes\ph(b_1))B^{-1}$. The outer $B^{-1}$ acts on the result by $h\mapsto\sum S((B^{-1})_1)h(B^{-1})_2$. This is invertible with inverse given by $B$. Removing it gives (3). Clearly (2) implies (3).

By the antipode formula \eqref{eq:S}, multiplication by $t$ and cancellation on the right convert assertion (2) into $J\ph=\ad(C)\ph J$ on $W$, $C=q/T$. The same calculation converts assertion (3) into this identity at $xt$. Both sides agree on $t$, whose common image $y^{-\la}-1$ cancels on the left. Thus they agree on $x$ and on all of $V$. Equivalently
\[
 hC=Ck,\qquad h=\theta\ph(x),\quad k=\ph\theta(x).
\]
The sets $h\ang y$ and $\ang y k$ intersect in at most one point. Two points would give $hy^\nu h^{-1}=y^\nu$ for some $\nu\ne0$ by abelianization, impossible since $h$ has $x$-coordinate $-\la$. The common measure has mass $\la^{-1}$, so $C=\la^{-1}y^r$. This gives the partner $y^{-r}\theta(f)$, whence $r=-m$ by the class-two calculation. Conversely \eqref{eq:theta} reverses the argument.
\end{proof}

\begin{cor}\label{cor:plus}
$\HH$ lies in $\Gi^{\Th}$, and $\HH^{\du}=\HH\cap\fix(\Del)$ is a closed subgroup of $\GT_0$.
\end{cor}
\begin{proof}
Apply Proposition~\ref{prop:tw}, Theorem~\ref{th:anti} and Proposition~\ref{prop:cycle}.
\end{proof}

Enriquez and Furusho \cite{EF4} study special derivations and stability under the exchange of zero and infinity. Ren's theorem \cite[Theorem 1.2]{Ren} concerns the regularization of a single Lie series of order at least three. Our single element is the \emph{image of a primitive generator under the action}. Applying the antipode only to the vector $fe$ is a different test. In particular the proof uses no degree filtration on the profinite group.

\section{Four-strand transport from the pentagon}\label{sec:pent}
Use the standard pure twists $x_{ij}$ in the pure braid group on four strands, and the notation $x_{I,J}$ for the pure twist between consecutive blocks. Let $f\in\Pi'$ satisfy
\begin{equation}\tag{P}\label{P}
 f(x_{23},x_{34})f(x_{1,23},x_{23,4})f(x_{12},x_{23})
 =f(x_{12},x_{2,34})f(x_{12,3},x_{34}).
\end{equation}
We can work in $\Pp=\widehat{P_4/Z(P_4)}=\widehat{P_5^*}$, the five-marked sphere presentation with the point at infinity marked fifth. Indeed the full twist splits off by a linking number, and all factors in \eqref{P} have trivial abelianization. Put
\[
 a=x_{23},\quad b=x_{12},\quad c=x_{15},\quad d=x_{45},\quad e_0=x_{34}.
\]
The block arguments in \eqref{P} are respectively $da^{-1},ca^{-1},ce_0^{-1},db^{-1}$, with the removed factors commuting with both arguments in each evaluation. Thus
\begin{equation}\label{eq:5}
 f(a,e_0) f(d,c) f(b,a)= f(b,c) f(d,e_0).
\end{equation}
Deleting the first strand gives \eqref{I} since $(a,b,c,d,e_0)$ maps to $(x,1,1,x,y)$.

\subsection{Three identities}
We detail the input from \cite[Part III, \S2]{Sch} to specify exactly how much of the braid argument is required. On tuples of pairs $(s_i,h_i)$ in any profinite group, the positive crossing on consecutive entries acts by
\[
 ((s,h),(t,k))\longmapsto ((sts^{-1},sk),(s,h)).
\]
This action is continuous by passage to finite quotients. Write $f(x_{12},x_{23})$ on a triple $(s_1,s_2,s_3)$ as $s_i'=g_i s_i g_i^{-1}$, where the auxiliary entries transform as $h_i'=g_i h_i$. It preserves $s_1s_2s_3$. Set
\[
 L(u,v)=f(u,(uv)^{-1}),\quad F(u,v)=f(u,v),\quad R(u,v)=f((uv)^{-1},v).
\]
Use subscripts $1,2,3,4$ on functions of two variables for the pairs
\[
 (s_1,s_2),\quad(s_1s_2,s_3),\quad(s'_2,s'_3),\quad(s'_1,s'_2s'_3).
\]
Then
\begin{equation}\label{eq:key}
 L_2L_1=L_4g_1,\qquad L_3g_2F_1=F_4g_1,\qquad F_3g_2R_1=g_3F_2 .
\end{equation}
For clarity, insert the identity in slot $i$ of the triple and compare the multiplier of that slot in \eqref{P}. If a triple has an identity at position $1,2,3$, respectively, the multiplier there is $L,F,R$ on the remaining two entries and the other multipliers are trivial. Indeed for $(1,u,v)$ each $x_{23}$ acts on the two surviving labels by conjugation by $uv$ and $x_{12}$ multiplies the empty strand's auxiliary entry by the current $u$. Removing the running power of $uv$ gives the letters $u,(uv)^{-1}$ on that entry. For $(u,v,1)$ the letters are $(uv)^{-1},v$ by the same calculation, and for $(u,1,v)$ they are $u,v$. The total exponents vanish. Doubling a strand multiplies both auxiliary entries by the same multiplier, as follows by crossing the two entries successively. Reading \eqref{P} from right to left therefore gives
\[
\begin{array}{c|cc}
 i&\text{left multiplier}&\text{right multiplier}\\ \hline
 1&L_2L_1&L_4g_1\\
 2&L_3g_2F_1&F_4g_1\\
 3&F_3g_2R_1&g_3F_2 .
\end{array}
\]
Only these three rows will be used.

\subsection{The exponent and the binary map}
In the free profinite product of two involutions $I,J$, define $m$ by $f(I,J)=(IJ)^m$. This group is $\Z\rtimes C_2$ with inversion action and rotation generator $IJ$. Its derived subgroup consists of even rotations. Thus $m\in2\Z$ and $\la=1+2m$. For any two involutions the same evaluation applies, by universality.

\begin{lem}\label{lem:unit}
The parameter $\la$ is a unit and $(\la,f)\in\G^\times$.
\end{lem}
\begin{proof}
As in \cite[Part III, \S4]{Sch}, take the inverse image of $(I,J,J)$ under the triple action in the dihedral group. Its entries are involutions. The second identity of \eqref{eq:key} gives $g_1=g_2(s_1s_2)^m$. Hence $IJ=g_2(s_1s_2)^\la g_2^{-1}$, forcing $\la$ to be a unit.

Now work in the free profinite product of three involutions $I,J,K$, whose even subgroup is free on $r=IJ,p=IK$: equivalently take the semidirect product of the free profinite group on $r,p$ with $I$ inverting both generators. Take
\[
 (s_1,s_2,s_3)=(r,J,K),\qquad U=s'_1,\quad V'=s'_2s'_3,\quad UV'=p.
\]
Here $L_1$ is a rotation in $\ang r$, $L_2$ a rotation in $\ang p$. The first identity gives $L_4 U L_4^{-1}=L_2 r L_2^{-1}$. Thus $U,p$ generate the even subgroup and are a free basis by Hopficity. In the free profinite coordinates $x\leftrightarrow U$, $y\leftrightarrow p^{-1}$ the defining images of $\ph$ are $L_2 r^\la L_2^{-1},p^{-\la}$. They generate as well.
\end{proof}

Define
\[
 H(u,v)=L(u,v)u^{-m}F(u,v)^{-1},\qquad
 C(u,v)=\ad(L(u,v))u^\la,\quad D(u,v)=\ad(H(u,v))v^\la .
\]
\begin{prop}[Binary product]\label{prop:binary}
For every pair $u,v$ in a profinite group,
\begin{equation}\label{eq:CD}
 C(u,v)D(u,v)=(uv)^\la .
\end{equation}
\end{prop}
\begin{proof}
The first two identities of \eqref{eq:key} give, on every triple,
\begin{equation}\label{eq:middle}
 L_4 g_1=L_2L_1,\qquad H_4 L_3 g_2=L_2 H_1 .
\end{equation}
Use the triple $(r,J,K)$ above. For the first pair, $F_1=L_1$ because the automorphism of the dihedral group fixing $r$ and sending $I$ to $J$ fixes all rotations. Thus $H_1=r^{-m}$, $R_1=r^m$, and $C_1 D_1=r^\la r^{-m}Jr^m=I$. For any involutive pair $(i,j)$, $L$ commutes with $ij$, $H=L(ij)^{-m}$ and
\[
 CD=L\,i(ij)^{-m}j(ij)^m L^{-1}=(ij)^\la .
\]
This applies to pairs 2 and 3. For the third entry, the third identity gives
\[
 H_4H_3g_3=L_2 H_1 J^{-m} R_1 F_2^{-1}=L_2 F_2^{-1}=H_2 .
\]
Here $m$ is even. Consequently
\begin{align*}
 C_4 D_4
 &= C_4\ad(H_4)(C_3D_3)\\
 &=\ad(L_2)(C_1D_1)\,\ad(H_2)K^\la
 =C_2D_2=p^\la.
\end{align*}
The pair $(U,V')=(U,U^{-1}p)$ freely generates the even subgroup. This proves the universal identity.
\end{proof}

\begin{rem}[Logical dependence]\label{rem:logic}
Expand \eqref{eq:CD} at $(u,v)=(y,x)$ and use \eqref{I}. Since $L(y,x)=f(z,y)^{-1}$, the result is exactly
\[
 y^\la f x^\la f^{-1}=y^m f(z,y)(yx)^\la f(z,y)^{-1}y^{-m}.
\]
The calculation is reversible. Thus this three-row argument proves \eqref{eq:theta} directly. It neither assumes \eqref{II} nor invokes the pentagon-to-hexagon theorem. It does not bypass the symmetry in \eqref{eq:theta}.
\end{rem}

\subsection{The split extension and the comparison map}
We use \cite[Lemmas 7.6 and 7.9]{EF1}. Write $\N=\ker\pr_5$, free on $(u_1,u_2,u_3)=(x_{15},x_{25},x_{35})$, $s=u_1u_2$, $p=u_1u_2u_3=d^{-1}$. Then $\Pp=\N\rtimes\ell(\Pi)$, where $\ell(x)=a,\ell(y)=b$. The discrete splitting completes: finite-index characteristic subgroups of the finitely generated kernel are cofinal, and the actions on the finite quotients factor through finite quotients of the acting group. The projection $\pi=(\pr_1,\pr_2)$ is given by
\[
\begin{array}{c|cccccccc}
 &a& b& c&d&e_0&u_1&u_2&u_3\\ \hline
 \pr_1&x&1&1&x&y&1&y&(xy)^{-1}\\
 \pr_2&1&1&y&(xy)^{-1}&y&y&1&y^{-1}xy
\end{array}
\]
In particular $\pr_2(d)=(xy)^{-1}$ differs from $\pr_1(d)$.

\begin{prop}\label{prop:alpha}
Put $\mathcal F=\ell(f)$, $\ph=\ph_{(\la,f)}$. There is an automorphism $\alpha$ of $\Pp$ with
\begin{gather}
 \alpha\ell=\ell\ph,\quad\alpha(\N)=\N,\quad
 \alpha(\ang{c,d})=\mathcal F\ang{c,d}\mathcal F^{-1},\label{eq:alpha}\\
 \ad(j)\pi\alpha=(\ph\times\ph)\pi,\qquad
 j=(f,\ y^{-m}f(y,(xy)^{-1})^{-1}).\label{eq:j}
\end{gather}
\end{prop}
\begin{proof}
On triples of labels let $\mathcal T_L$ split the product by $(C,D)$ first at $(s_1s_2,s_3)$, then split the first block by conjugating $(C_1,D_1)$ by $L_2$. Thus its entries are
\[
 (\ad(L_2)C_1,\ \ad(L_2)D_1,\ D_2).
\]
Define $\mathcal T_R$ by $(C_4,\ad(H_4)C_3,\ad(H_4)D_3)$ on the primed triple. By \eqref{eq:middle} the first two entries agree, and by \eqref{eq:CD} the products agree. Writing $\mathcal B$ for the triple action of $f(b,a)$, we have $\mathcal T_L=\mathcal T_R\circ\mathcal B$.

Define $\alpha_N$ on $\N$ by the three words of $\mathcal T_L$. In the free basis $u_1,s,p$ it sends
\[
 p\mapsto p^\la,\quad s\mapsto\ad(f(s,p^{-1}))s^\la,\quad
 u_1\mapsto\ad(f(s,p^{-1}) f(u_1,s^{-1}))u_1^\la .
\]
To see invertibility, write this substitution as $B\circ A$. The map $A$ acts on $(s,p^{-1})$ by Lemma~\ref{lem:unit} and sends $u_1$ to $f(s,p^{-1})u_1f(s,p^{-1})^{-1}$. It is an automorphism by the free basis property. The map $B$ fixes $s,p$ and sends $u_1$ to $\ad(f(u_1,s^{-1}))u_1^\la$. On $(u_1,s^{-1})$ this is the rank-two automorphism precomposed with inverse powering on the second generator alone. In $B\circ A$ the outer conjugator $f(s,p^{-1})$ is therefore unchanged by $B$.

For a braid $h$ in the splitting, substitution by its label action on the $u_i$ is $n\mapsto h^{-1}nh$. Indeed for $b$ this conjugates the first pair by $s$ and fixes $u_3$, and for $a$ it conjugates the last pair by $u_2u_3$ and fixes $u_1$, by the pure braid relations. Substitution reverses composition. Hence $\mathcal B$ induces $\ad(\mathcal F)$ by \eqref{I}. In particular $\alpha_N=\ad(\mathcal F)\alpha_R$ with $\alpha_R$ the right substitution on unprimed variables. Since $\mathcal T_L$ is equivariant under simultaneous conjugation of the first two inputs by $s^\la$ and their output product is conjugate to $s^\la$ by $L_2$, we have
\[
 \alpha_N(b^{-1}nb)=b^{-\la}\alpha_N(n)b^\la.
\]
Explicitly $s,p,L_2$ stay fixed and each of the first two outputs is conjugated by $L_2s^\la L_2^{-1}$. The right substitution gives the corresponding relation for $a$ on the last pair. Conjugating by $\mathcal F$ gives the required action for $\alpha(a)=\mathcal F a^\la\mathcal F^{-1}$. This proves compatibility with the semidirect product. On $(c,d)$ the right substitution acts by $\ph$, giving \eqref{eq:alpha}.

For \eqref{eq:j} the first projection on $(s,p^{-1})$ uses $f(y,x)=f^{-1}$ and $u_1$ disappears. In the second, $s,u_1$ both project to $y$, $p$ to $xy$. Put $l=f(y,(xy)^{-1})$. The projected substitution takes $y$ to $ly^\la l^{-1}$ and $xy$ to $(xy)^\la$. Formula \eqref{eq:CD} at $(y,y^{-1}xy)$ gives
\[
 l^{-1}(xy)^\la l=(y^m f)x^\la(y^m f)^{-1}y^\la .
\]
Thus $y^{-m}l^{-1}$ normalizes the second projection as claimed. On $a,b$ the assertion follows immediately from the table.
\end{proof}

\section{Fox matrices and the harmonic condition}\label{sec:mat}
Let $\mathbf U=(u_i-1)_{i=1}^3$ be a column. In $\Z[[\Pp]]$ define $\mathcal R(g)$ by
\[
 \mathbf U g=\mathcal R(g)\mathbf U,\qquad R(g)=\pi(\mathcal R(g)),\qquad \rho=R\ell .
\]
The entries are unique since $\ell(\Pi)\times\N\to\Pp$ is a homeomorphism and the kernel of projection on the first group ring is free on the $u_i-1$ as a left module by Lemma~\ref{lem:fox}. These are continuous matrix representations, extended linearly. For $n\in\N$,
$\mathcal R(n)=1+\mathbf U Dn$ with $Dn$ the row of Fox derivatives.

Write $X=y\otimes1$, $Y=1\otimes y$, $P=x\otimes1$, $Q=1\otimes x$, $Z=Y^{-1}QY$. Put
\[
 r=(X-1,1-Y,0),\quad l=(Y,-1,0)\tr,\quad D=(X-1)(1-Y^{-1}),\]\[
 v=\begin{pmatrix}0\\1\\-X^{-1}\end{pmatrix}(1-X)Y^{-1}e^{\otimes2}.
\]
The entries of $v$ belong to $M\ct M$. By \cite[Lemma 7.11 and (7.2.8)]{EF1}, or by expanding the conjugations above,
\begin{equation}\label{eq:rho}
 \rho(y)=1+lr,\qquad
 \rho(x)=\begin{pmatrix}
 P&0&0\\
 0&(1-X)P+Z&(1-X)PX\\
 0&P-ZX^{-1}&PX
 \end{pmatrix}.
\end{equation}
In particular $R(c)v=R(d)v=\rho(x)v=v$. For $d$ use the derivative of $p=u_1u_2u_3$.

\begin{lem}[Cleared identities]\label{lem:clear}
For $w=\gamma+ht\in W$ put $L_w=\gamma+r\rho(h)l$. Then
\[
 r\rho(w)=L_w r,\qquad L_w D=D\Delta w,\qquad
 r\rho(g)v=D\Delta(ge)\quad(g\in V).
\]
\end{lem}
\begin{proof}
The first identity is immediate. For the second, the discrete matrix computation \cite[Lemma 7.12]{EF1} gives, for $j>0$,
\[
 r\rho(x^j)l=(X-1)P^j+(1-Y^{-1})Q^jY
 -\sum_{i=1}^{j-1}(X-1)P^i(1-Y^{-1})Q^{j-i}Y .
\]
Right multiplication by $D$ gives exactly $D\Delta B_j$ by \eqref{eq:bj}. Continuity in $j\in\Z$ gives all integer indices. The first identity and right cancellation of $X-1$ show $L$ is multiplicative. This proves the second identity by generation, including $y^{-1}$ by inversion. Finally write $g=w+h'(x-1)$ and use $\rho(x)v=v$, $rv=De^{\otimes2}$. No element of the profinite group ring has been localized.
\end{proof}

\begin{lem}\label{lem:meas}
In $V\ct V$ the centralizer of $XY$ is $A\ct A$. On $M$ the $x$-fixed measures are $\Z e$, also with an arbitrary passive profinite set as a further factor.
\end{lem}
\begin{proof}
Work over $\zz_p$. In either action the fixed locus of every nontrivial open subgroup of the pro-$p$ part of the acting procyclic group is the same. For simultaneous conjugation this is $(\ang y)^2$ by Lemma~\ref{lem:fox}. For left translation on $\Pi/\ang x$, $g^{-1}x^\nu g\in\ang x$ implies $g^{-1}x^\nu g=x^\nu$ by abelianization, hence $g\in\ang x$.

On any clopen set disjoint from this locus the $p$-orbit lengths in successively finer equivariant finite quotients tend uniformly to infinity. Otherwise compactness gives a point fixed by an open subgroup, by taking the nested closed sets on which a fixed power acts trivially modulo the quotients. Starting with a quotient representing the clopen, the contribution above any one of its points is divisible by arbitrarily large powers of $p$ by the orbit length ratios. This proves concentration on the fixed locus. The proof is unchanged with a passive factor.
\end{proof}

\begin{thm}\label{th:cov}
Every $f\in\Pi'$ satisfying \eqref{P} gives $(1+2m,f)\in\HH^{\du}$ with $m$ determined by the dihedral evaluation. In particular $\GT\subseteq\HH^{\du}$.
\end{thm}
\begin{proof}
Use Proposition~\ref{prop:alpha} and write $\alpha(\mathbf U)=P_0\mathbf U$ and $K=j\pi(P_0)$, where a group pair acts by left multiplication on every entry. The chain rule applied to the inverse shows $P_0$ is invertible. With $\Phi=\ph\ct\ph$, applying $\alpha$ to $\mathbf U g=\mathcal R(g)\mathbf U$ and using \eqref{eq:j} gives
\begin{equation}\label{eq:K}
 \Phi(R(g))K=KR(\alpha(g)).
\end{equation}

\emph{Row.} At $b$, since $rl=XY-1$, the rank-one formula reads
\[
 \Phi(l)\Phi(r)K=KlT_\la(XY)r .
\]
Taking the second row and then cancelling the first entry $X-1$ of $r$ on the right gives
\[
 \Phi(r)K=u r,\qquad KlT_\la(XY)=\Phi(l)u .
\]
The left side of the latter equation is a left-invertible column, so $u$ has a left inverse and is a unit by passage to finite rings. Compute $\Phi(r)KlT_\la(XY)$ in two ways. This gives $[u,(XY)^\la]=1$, hence $u,u^{-1}\in A\ct A$ by Lemma~\ref{lem:meas}. Now \eqref{eq:K} on $\ell(w)$ gives $\Phi(L_w)u=uL_{\ph(w)}$ by row cancellation. As
\[
 \Phi(D)=ED,\qquad E=T_\la(X)T_\la(Y^{-1}),
\]
Lemma~\ref{lem:clear} and cancellation of $D$ on the left give \eqref{W} with $B_0=E/u$.
Each marginal of $B_0$ centralizes $W$ by applying one counit. An element of $A$ commuting with $xt$ commutes with $x$ by cancellation of $t$. The intersection $x\ang y\cap\ang y x=\{x\}$ then shows it is scalar. Thus $B=B_0/\eps^{\otimes2}(B_0)$ is counital and still gives \eqref{W}.

\emph{Column.} By \eqref{eq:alpha} and \eqref{eq:K}, $K\rho(f)v$ is fixed by $\Phi R(c),\Phi R(d),\Phi R(a)$. Indeed the images of $c,d$ lie in $\mathcal F\ang{c,d}\mathcal F^{-1}$ and $\alpha(a)=\mathcal F a^\la\mathcal F^{-1}$. The first two conditions give the shape
\[
 (0,h,-X^{-\la}h)\tr .
\]
Use $\mathcal R(n)=1+\mathbf U Dn$ at $n=u_1,p$ and cancel $Y^\la-1$ on $M\ct M$. This cancellation, and its first-factor counterpart, follow from the free $\ang y$-action on $\Pi/\ang x$ by the $y$-coordinate, using the same orbit argument as in Lemma~\ref{lem:fox}. Formula \eqref{eq:rho} gives
\[
 Y^{-\la}(1\otimes\ph(x))Y^\la h=h.
\]
Thus $h=H_0\otimes y^{-\la}fe$ for some $H_0\in M$, by Lemma~\ref{lem:meas} and $\ang{x^\la}=\ang x$. Applying $\Phi(r)$ yields
\[
 uD\Delta(fe)=(1-Y^\la)h
 =-T_\la(Y^{-1})(1-Y^{-1})(H_0\otimes fe).
\]
Cancel $1-Y^{-1}$ and substitute $B_0=E/u$. After scalar normalization this gives
$(X-1)B^{-1}\Delta(fe)=H_1\otimes fe$ for some $H_1\in M$. The second counit gives $H_1=(y-1)fe$. Cancelling $X-1$ proves \eqref{M}.

Finally \eqref{I} follows from \eqref{P}. If $(\la_0,f)\in\GT$, evaluating \eqref{II} at involutions $I,J$ gives $m_0=(\la_0-1)/2=m$ when $m_0$ is even. Indeed $f(I,(IJ)^{-1})=f(J,(IJ)^{-1})$ is a rotation, so these terms cancel by duality. For odd $m_0$ the equation reads $(IJ)^{-m_0}J(IJ)^m I=1$, so $m_0=-m-1$. These are the two global signs. The unit $(-1,1)$ belongs to $\HH^{\du}$ with twist one, since inversion of each generator exchanges the two defining series in Theorem~\ref{th:cont} and inverts $y$. Right multiplication by it changes only the sign of $\la$.
\end{proof}

\begin{cor}[Profinite pentagon and hexagon, cf. {\cite[Part III]{Sch}}]\label{cor:both}
For $f\in\Pi'$ satisfying \eqref{P}, the parameters for which \eqref{II} holds are precisely $\pm(1+2m)$, where $f(I,J)=(IJ)^m$. Both pairs are units.
\end{cor}
\begin{proof}
The positive choice of sign in the displayed parametrization gives a member of $\HH^{\du}$ by Theorem~\ref{th:cov}. The same is true after right multiplication by $(-1,1)$. Theorem~\ref{th:anti} gives $\Th$-fixity, while \eqref{I} gives $\Del$-fixity. Proposition~\ref{prop:cycle} gives \eqref{II}. The involution evaluation in the preceding proof excludes any other parameter, independently of invertibility of $\ph$. Remark~\ref{rem:logic} explains the shorter direct route.
\end{proof}

\section{Recovering the pentagon over one prime field}\label{sec:lift}
Fix any prime $\ell_0$ and use the same unspecialized matrices $\mathcal R$ over $k=\F_{\ell_0}$. Set
\[
 r_*=(u_2-1,1-u_1,0),\quad
 v_*=(0,1,-u_2^{-1})\tr(1-u_2)u_1^{-1},\qquad
 G_0=f(e_0,d)f(c,b)f(a,e_0).
\]
Consider the single equation in $k[[\Pp]]$
\begin{equation}\tag{L}\label{L}
 r_*\mathcal R(\mathcal F)v_*=r_*\mathcal R(G_0)v_*,
 \qquad \mathcal F=f(a,b).
\end{equation}
In particular the right side does not include a fourth factor $f(d,c)$.

\begin{defn}
Set $\D_{\ell_0}=\{(\la,f)\in\HH:\text{\eqref{L} holds over }\F_{\ell_0}\}$.
\end{defn}

\begin{thm}\label{th:lift}
For $f\in\Pi'$ the single coefficient condition \eqref{L} is equivalent to \eqref{P}, without a separate duality assumption. Consequently $\D_{\ell_0}=\GT$ as closed subgroups of $\G^\times$.
\end{thm}
\begin{proof}
Write $h=\mathcal F^{-1}G_0$. Deletion of strand five sends both $\mathcal F,G_0$ to $f(x,y)$, so $h\in\N$. Subtract the two coefficients, using $\mathcal R(\mathcal F)\mathbf U=\mathbf U\mathcal F$. The difference, right minus left, is
\[
 (u_2u_1-u_1u_2)\mathcal F
 (D_2h-D_3h\,u_2^{-1})(1-u_2)u_1^{-1}.
\]
The commutator $[u_2,u_1]$ has infinite $\ell_0$-part by the class-two quotient of the free kernel, so the left factor cancels by Lemma~\ref{lem:fox}, as does the right factor. The remaining expression is the derivative with respect to $u_2$ in the basis $u_1,u_2,u_2u_3$, since
\[
 u_3-1=u_2^{-1}\big((u_2u_3-1)-(u_2-1)\big).
\]
Its vanishing is equivalent to $h\in\ang{u_1,u_2u_3}=\ang{c,d}$. Indeed project $h-1$ to the coset module of this subgroup for necessity and use the Fox rule for sufficiency. Distinct cosets remain distinct even over the prime field.

On this subgroup $\pr_2$ is injective: the images of $u_1,u_2u_3$ are $y,y^{-1}xy$, a free basis. The table gives $\pr_2(h)=f(y,(xy)^{-1})=\pr_2(f(c,d))$. Thus \eqref{L} says exactly
\begin{equation}\label{eq:three}
 f(e_0,d)f(c,b)f(a,e_0)=f(a,b)f(c,d).
\end{equation}
Applying $\pr_1$ gives $f(y,x)f(x,y)=1$. With this duality, \eqref{eq:three} rearranges to \eqref{eq:5}. Conversely \eqref{eq:5} gives duality and hence \eqref{eq:three}. The group assertion now follows from Corollary~\ref{cor:plus} and Theorem~\ref{th:cov}.
\end{proof}

\begin{rem}
Specializing by $\pi$ and evaluating on $e^{\otimes2}$ takes the left side of \eqref{L} to $D\Delta(fe)$ reduced modulo $\ell_0$. But $\pi(u_2u_1-u_1u_2)=0$. Thus the specialized equality holds for \emph{every} $f\in\Pi'$. This loss of information explains the distinction between the two tests. The ring in \eqref{L} retains all finite group quotients, even for $\ell_0=2$.
\end{rem}

\section{Rational comparison and the Gamma correction}\label{sec:rat}
In this section use the augmentation completions over a commutative $\Q$-algebra $k$. For a shuffle group-like $g$ with zero linear terms put
\[
 \Gamma_g(t)=\exp\left(\sum_{n\ge1}\frac{(-1)^{n+1}}n
 (g\mid(\log x)^{n-1}\log y)t^n\right).
\]
\begin{prop}\label{prop:gamma}
If $c\in k[[\log y]]$ has constant term one and $cge$ is harmonic group-like, then
\[
 c=\Gamma_g(-\log y)^{-1}\exp(\beta\log y),\qquad\beta\in k.
\]
Consequently replacing the Gamma correction by an existential correction in \cite[Theorem 4.5]{EF3} leaves $\DM(k)$ unchanged.
\end{prop}
\begin{proof}
First work on the de Rham side with letters $e_0,e_1$ and free harmonic generators $Y_n=-e_0^{n-1}e_1$. Suppose $\Psi$ is shuffle group-like with zero linear terms and $d(e_1)\Psi\cdot1$ is harmonic group-like. In the commutative quotient put
\[
 P_n=[s^n]\log(1+\sum_{i\ge1}Y_i s^i).
\]
These are primitive polynomial coordinates by triangularity. The logarithm of the abelianized group-like is therefore $\sum b_nP_n$: an additive formal series in primitive variables is linear over a $\Q$-algebra, as seen by doubling. Comparison of terms linear in $Y_n$ gives $b_n=-(\Psi\mid e_0^{n-1}e_1)$ for $n\ge2$. Set $Y_i=0$ for $i>1$. The pure $e_1$ series of $\Psi$ is one, so
\[
 \log d(e_1)=-b_1e_1+\sum_{n\ge2}(\Psi\mid e_0^{n-1}e_1)e_1^n/n.
\]
This proves the assertion in de Rham coordinates.

Choose a rational associator of parameter one. The comparison of \cite[Lemmas 4.3--4.4]{EF3} sends $\Gamma_g(-\log y)^{-1}ge$ to $\Gamma_\Psi(-e_1)^{-1}\Psi\cdot1$ for the associated product $\Psi$ of the associator with $\operatorname{iso}^G(g)$. This product has zero linear terms. The comparison intertwines left multiplication by $\log y$ with multiplication by $e_1$, since the parameter is one and the Gamma multiplier commutes with $e_1$. Thus the image of $cge$ has correction
$c(e_1)\Gamma_g(-e_1)\Gamma_\Psi(-e_1)^{-1}$, using $c(e_1)$ for substitution in the $\log y$ coordinate. Apply the de Rham calculation and cancel. The converse change by an exponential preserves group-likeness.
\end{proof}

\begin{cor}
For every $p$, $\iota_p(\HH)\subseteq\DM_p$. The same inclusion holds for $\D_{\mathrm{old}}$. For the example of Theorem~\ref{th:eight}, no exponential multiple of the rational inverse Gamma correction belongs to $\zz_2[[\zz_2]]$.
\end{cor}
\begin{proof}
The continuous maps to pro-$p$ modules and then rational power series respect $\Delta$ by density, with the coefficientwise $p$-adic topology. In logarithmic coordinates $u,v$ let $b(u,v)=\log B(e^u,e^v)$. It is a normalized additive two-cocycle in the sense
\[
 b(u,v)+b(u+v,w)=b(u,v+w)+b(v,w).
\]
Set $h(0)=0$, $h'(u)=-\partial_2 b(u,0)$. Differentiating in $w$ at zero and integrating yields $b(u,v)=h(u)+h(v)-h(u+v)$. Thus $c=\exp h(\log y)$ gives \eqref{C} over $\Q_p$. By Proposition~\ref{prop:gamma} this is the inverse Gamma correction up to an exponential. To recover the quadratic term without assuming duality, use Theorem~\ref{th:anti} with $y=\exp v$:
\[
 \exp(h(-v)+h(v))=B(e^{-v},e^v)=
 \frac{\sinh(\la_p v/2)}{\la_p\sinh(v/2)}
 =1+\frac{\la_p^2-1}{24}v^2+O(v^4).
\]
On the left the coefficient of $v^2$ is $(f\mid\log x\log y)=\rho_2(f)_p$ by the Gamma formula and class-two collection. Thus $\la^2=1+24\rho_2(f)$ on all of $\HH$. Apply \cite[Theorem 4.5]{EF3}. For $\D_{\mathrm{old}}$ use its two defining conditions directly.

For the last assertion the rational corrected vector is group-like by the first inclusion and the Galois embedding. If its exponential multiple were integral, the identity would descend to the integral pro-$2$ tensor square. Indeed the free pro-$p$ completed ring is the noncommutative formal series ring on $x-1,y-1$ over $\zz_p$: the substitutions in both directions are continuous, using the nilpotent augmentation ideals in finite $p$-group reductions and the pro-$p$ group of series with constant coefficient one. The module has coordinates given by the empty word and words ending in $y-1$, and the tensor square by pairs of these. Extension to rational series is injective on every coordinate. This contradicts Theorem~\ref{th:eight}.
\end{proof}

\section{What remains open}
The ordinary subgroup $\HH^{\du}$ imposes neither a choice of prime nor an unspecialized matrix coefficient. Does it satisfy \eqref{L}? A positive answer would identify it with $\GT$. A second problem is to derive \eqref{W} at $x(y-1)$ directly from \eqref{P} without the binary product formula. By Theorem~\ref{th:anti}, a counital twist at this one element suffices for the transposition, and the first-strand deletion supplies the other transposition. Such a calculation would give a genuinely harmonic proof of the profinite hexagon implication. The comparison in \S\ref{sec:mat} uses \eqref{eq:CD} both to build the substitution and to normalize the second projection.

There is a structural reason for this difficulty. Even allowing an arbitrary conjugator in the second projection does not avoid the transposition.

\begin{prop}\label{prop:obstacle}
Let $(\la,f)$ be a unit satisfying \eqref{I} and $l=f(y,(xy)^{-1})$. Let $\eta$ be the endomorphism given in the basis $y,xy$ by $y\mapsto ly^\la l^{-1}$, $xy\mapsto(xy)^\la$. There exists $j_2\in\Pi$ with $\ad(j_2)\eta=\ph$ if and only if \eqref{eq:theta} holds. In this case $j_2=y^{-m}l^{-1}$. No pentagon is needed.
\end{prop}
\begin{proof}
Evaluation at $y$ forces $j_2=y^k l^{-1}$ by Lemma~\ref{lem:fox}. Evaluation at $xy$ and conjugation by $y^\la$ give a partner
\[
 y^\la j_2 y^{-1}=y^{\la+k-1}f((yx)^{-1},y)
\]
because $l^{-1}=f((xy)^{-1},y)$ under duality. The class-two calculation forces $k=-m$, and the steps are reversible.
\end{proof}

Here is an explicit matrix target for the second problem. Use the dihedral parameter from Lemma~\ref{lem:unit} and set $g=fx^\la f^{-1}$, $U=g(y^\la-1)$. It suffices to produce a counital $B\in(A\ct A)^\times$ satisfying
\begin{equation}\label{eq:target}
 r\rho(g)l\, T_\la(XY)D B
 =D B\,(U\otimes1+1\otimes U).
\end{equation}
Indeed $\rho(y^\la-1)=l T_\la(XY)r$ by \eqref{eq:rho}, so Lemma~\ref{lem:clear} identifies the left side with $D\Delta(U)B$. Left cancellation of $D$ gives exactly \eqref{W} at $xt$. The only braid matrices in \eqref{eq:target} are the two explicit matrices of \eqref{eq:rho}. No automorphism of $\Pp$ occurs in this formulation.

\subsection*{Finite checks}
The accompanying Python file verifies the mixed sign at five over all generating pairs of $A_5$, the order-two character calculation modulo eight, and the cleared row identity of Lemma~\ref{lem:clear} in the discrete group ring for $-6\le j\le6$. The checks are independent of the proofs. Of the 2280 generating pairs, 960 fail the inertia test and 2160 fail \eqref{II}.

\end{document}